\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\indep}{\mathrel{\perp\!\!\!\perp}}
\DeclareMathOperator{\supp}{supp}
\newcommand{\spec}{\mathcal Q}

\hypersetup{pdfauthor={Junho Yeo},pdftitle={Optimal Entropy Ratios and Secret Support Sizes on Cactus Graphs}}
\begin{document}

\title[Secret supports on cactus graphs]{Optimal Entropy Ratios and Secret Support Sizes\\ on Cactus Graphs}

\author{Junho Yeo}
\address{Independent Researcher}
\email{i@junho.io}
\urladdr{https://orcid.org/0009-0005-7827-6941}

\date{December 22, 2026}


\begin{abstract}
For perfect secret sharing on subcubic cacti of girth at least six
with at least one edge, we determine the optimal ratio of maximum
share entropy to secret entropy and all secret support sizes attaining it.
Let $H$ be induced by the vertices of degree at least three.
If $H$ contains a cycle, the ratio is two. In this case every
integer $q\ge2$ occurs if each component of $H$ has at most one cycle;
otherwise exactly the perfect squares occur. For each integer $g\ge6$, the
smallest order of two connected subcubic cacti of girth at least $g$
with the same degree sequence and optimal ratio two but different
support spectra is $4g-1$.
If $H$ is a forest, splitting the degree-two vertices gives a forest
of maximum core size $k$. A core is a connected set in which every
vertex has a neighbor outside the set. The ratio is $2-1/k$ and exactly the $k$th
powers occur, even without the degree bound.
For a cactus of girth at least five with a new leaf at each vertex,
the ratio is $1+p/b$ and exactly the $b$th powers occur, where $p/b$
is the maximum number of edges per vertex over nonempty induced
subgraphs of the original cactus, in lowest terms.
We assume neither linearity nor uniformity.
\end{abstract}

\maketitle

\section{The same entropy ratio, different secret sizes}

Join two hexagons by a bridge and attach a leaf at every cycle vertex
except the two ends of the bridge. Subdivide one edge. If it is the
bridge, every secret size $q\ge2$ attains the optimal entropy ratio
of two. If it is a leaf edge, the ratio is still two but only squares
attain it. The two graphs have the same degree sequence, the same cycle
lengths and the same number of vertices, 23. This is the smallest
possible order for such a pair among connected subcubic cacti of girth at least six
(Corollary~\ref{cor:matched}).

\subsection{The model}
A cactus is a finite simple graph in which every edge lies in at most
one simple cycle. We allow disconnected graphs, assume at least one
edge unless otherwise stated, and give a forest infinite girth.
In a perfect scheme on $G$ the secret $S$ and the shares $(X_v)_{v\in V(G)}$
are finite random variables, $d=H(S)>0$, and
\[
 H(S\mid X_u,X_v)=0\quad(uv\in E(G)),\qquad
 I(S;X_A)=0\quad(A\text{ independent in }G).
\]
Here $X_A$ is the tuple on $A$. We say an observation \emph{recovers}
if it determines $S$, and is \emph{private} if it is independent of
$S$. Every singleton is private. We use base-two logarithms and write
\[
 \rho=\frac{\max_v H(X_v)}{H(S)},\quad
 \sigma(G)=\inf \rho,\quad
 \spec(G)=\{|\supp S|:\rho=\sigma(G)\}.
\]
The infimum and the support spectrum range over all finite perfect
schemes. Only symbols of positive probability count. Write
$\mathcal P_k=\{t^k:t\in\Z,\ t\ge2\}$.

\subsection{The classification}
Let $H$ be the graph induced by the vertices of degree at least three
in $G$. When $H$ is a forest, split each vertex of degree two in $G$
into a separate copy for each of its two incident edges, adding a
fresh leaf at each copy. Write $k$ for the largest order of a connected
set in the resulting forest whose members all have neighbors outside
the set. Theorems~\ref{thm:split} and~\ref{thm:branch} give the
following complete classification for girth at least six and maximum
degree at most three.
\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
Structure of $H$ & $\sigma(G)$ & $\spec(G)$\\\midrule
A forest & $2-1/k$ & $\mathcal P_k$\\
Cyclic, at most one cycle in each component & $2$ & $\mathcal P_1$\\
At least two cycles in some component & $2$ & $\mathcal P_2$\\\bottomrule
\end{tabular}
\end{center}
The first two rows hold without a degree bound. In the last row
we identify the precise degree condition for finite attainment at
two. The proof finds a common random variable at a branch. Conditional
on a fixed central symbol, exactly $\sqrt q$ secret values give any
particular supported value of that common variable, where $q=|\supp S|$.
An identity of entropies alone would not imply this integer count.

We first treat a different class, in which ratios above two already
occur. With private leaves at every vertex, the denominator of the
largest induced edge density determines the spectrum
(Theorem~\ref{thm:density}). The equality argument there supplies
the tree case used by the splitting proof. For girth at least $g\ge5$
the same density calculation gives the unattained supremum
$1+g/(g-1)$ over finite cacti (Corollary~\ref{cor:cactus-sup}).

\subsection{Relation to earlier work}
Csirmaz and Tardos~\cite{CT} proved the core lower bound and determined
the information ratio of every tree. The forest preprint~\cite{Forest}
determines the support spectrum for forests. When $H$ has no edges,
Csirmaz and Ligeti~\cite{CL09} studied the ratio at girth at least
six, and Gyarmati and Ligeti~\cite[Corollary~1]{GL21} determined it
without a girth restriction. Our splitting theorem allows edges in
$H$ provided that $H$ is a forest.

Hars\'anyi and Ligeti~\cite[Theorem~2.5]{HL19} determined the ratio
for generalized sunlets under an arc-length condition. Gyarmati
treated all unicyclic graphs~\cite{Gy24}; see~\cite[Chapter~5]{Gy}
for the one-cycle splitting argument. For several cycles meeting at
one vertex, Bagherpour, Janbaz and Zaghian~\cite[Theorem~3.1]{BJZ19}
determined the ratio at girth at least five, both with and without
a single leaf at the common vertex.

For subcubic cacti of girth at least six with a cycle in $H$, the
lower bound for a cycle with a leaf at each vertex
(a sunlet)~\cite[Theorem~2.6]{GL} and Stinson's upper bound
$(\Delta+1)/2$ for maximum degree $\Delta$~\cite{Stinson,CL}
already give $\sigma(G)=2$. We determine which secret support sizes
attain this value. The issue in extending the splitting argument
is that witnesses for different cycles need not be simultaneously
private after projection. Section~\ref{sec:split} uses conditional
entropy to remove one arc at a time and tracks a marginal law through
the equality cases.

\section{Density and private leaves}\label{sec:density}

Let $H$ be a nonempty finite cactus: each edge belongs to at most
one cycle. We allow several components and regard forests as having
infinite girth. Form $H^+$ by attaching one or more new leaves to
\emph{each} vertex of $H$. Write
\[
 e_H(U)=|E(H[U])|,\qquad
 \lambda(H)=\max_{\varnothing\ne U\subseteq V(H)}
                 \frac{e_H(U)}{|U|}=\frac{p}{b},
 \qquad \gcd(p,b)=1,\quad b>0 .
\]
In particular, $(p,b)=(0,1)$ if $H$ has no edges.

\begin{theorem}[Density and support spectrum]\label{thm:density}
If $H$ has girth at least five, then
\[
 \sigma(H^+)=1+\frac pb,\qquad
 \spec(H^+)=\{t^b:t\in\Z,\ t\ge2\}.
\]
In every attaining scheme the secret is uniform. For $q=|\supp S|=t^b$,
each vertex belonging to any maximizing set $U$ has a uniform share
on $t^{b+p}$ symbols. This is also the smallest possible value of
$\max_v|\supp X_v|$ among attaining schemes with this $q$.
\end{theorem}

The density is taken \emph{before} adding the leaves. On a tree
with $n$ vertices it is $(n-1)/n$. On a cycle it is one, so all
secret sizes occur. For the cycle with one leaf at every vertex,
the ratio two is known even for a cycle of length four
\cite[Theorem~2.6]{GL}. If two cycles of $H$ share a vertex,
then $\sigma(H^+)>2$.

\subsection{A sum inequality and its equality case}

A nonempty vertex set $C$ in an ambient graph $G$ is a \emph{core}
if $G[C]$ is connected and there are distinct pairwise nonadjacent
vertices $v'$ outside $C$, one for each $v\in C$, such that the only
neighbor of $v'$ in $C$ is $v$. Write $Y_v=X_{v'}$.
The core inequality of Csirmaz and Tardos~\cite{CT} gives a lower
bound of $(2|C|-1)d$ on the sum of the core entropies, where
$d=H(S)$. For a cube of dimension $r$ with a leaf at each vertex,
Gyarmati and Ligeti~\cite[preprint, Lemma~3.4]{GL20} obtained the
bound $(r+2)2^{r-1}d=(n+e)d$ on the original $n$ vertices with $e$
cube edges. We prove a bound of the same form for witnessed cacti
and determine the conditional laws at equality.

\begin{theorem}[Witnessed cactus inequality]\label{thm:witnessed-sum}
Suppose that $C$ is a core and $G[C]$ is a cactus of girth at
least five, with $n$ vertices and $e$ edges. Then
\begin{equation}\label{eq:density-sum}
 \sum_{v\in C} H(X_v)\ \ge\ (n+e)d .
\end{equation}
At equality $S$ and every $X_v$ for $v\in C$ are uniform on their
respective supports, even when the individual entropies differ.
For every $D\subseteq C$ and every supported value of
$(S,Y_{C\setminus D})$, the conditional law of $X_D$ is uniform
on exactly $q^{|D|}$ points.
\end{theorem}

\begin{proof}
Call a tuple private if it is independent of $S$, and say it recovers
if it determines $S$. We use privacy of \emph{every} independent
set of $G$. If $(U,W)$ and $(V,W)$ are private and $(U,V,W)$
recovers, expanding $I(U;V,S\mid W)$ in two orders gives
\begin{equation}\label{eq:density-shift}
 I(U;V\mid S,W)=d+I(U;V\mid W).
\end{equation}
We write $A-v=A\setminus\{v\}$ and use the empty tuple as a constant.

\medskip\noindent\emph{The witness contribution.}
We give the witness calculation from the tree case
\cite[Theorem~2.1]{Forest} because its equality conditions will be
used without a tree assumption. Order the witnesses arbitrarily;
let $F_v$ consist of the indices before $v$. Expand $I(X_C;Y_C\mid S)$
in this order, taking $X_v$ first at step $v$. The tuples $Y_C$
and $(X_v,Y_{C-v})$ are private, and $(X_v,Y_v)$ recovers.
By~\eqref{eq:density-shift},
\begin{equation}\label{eq:density-witness}
 \begin{aligned}
 H(X_C\mid S)
 &=nd+H(X_C\mid S,Y_C)+\sum_{v\in C}I(X_v;Y_v\mid Y_{F_v})\\
 &\quad+\sum_{v\in C}I(Y_v;X_{C-v}\mid S,X_v,Y_{F_v}).
 \end{aligned}
\end{equation}

\medskip\noindent\emph{The edge contribution.}
For $A\subseteq C$ put
\[
 T(A)=\sum_{v\in A}H(X_v)-H(X_A\mid S).
\]
This vanishes on singletons. For a partition $A=P\sqcup Q$,
\[
 T(A)=T(P)+T(Q)+I(X_P;X_Q\mid S).
\]
We use a conditional version of the matching argument
in~\cite[preprint, Lemmas~3--5 and~8]{CL}.
Suppose the edges crossing the partition form a matching
$a_j b_j$, $1\le j\le r$, with $a_j\in P$, $b_j\in Q$, and
$U=\{a_1,\ldots,a_r\}$ independent. Set $W_j=(X_{a_i})_{i<j}$.
Both $(X_{a_j},W_j)$ and $(X_{b_j},W_j)$ are private: $b_j$
has no other neighbor in $P$. Taking the $a_j$ first on the $P$
side and using~\eqref{eq:density-shift} gives
\begin{equation}\label{eq:density-matching}
 \begin{aligned}
 I(X_P;X_Q\mid S)
 &=rd+\sum_{j=1}^r I(X_{a_j};X_{b_j}\mid W_j)\\
 &\quad+\sum_{j=1}^r I(X_{a_j};X_{Q-b_j}\mid S,W_j,X_{b_j})\\
 &\quad+I(X_{P\setminus U};X_Q\mid S,X_U).
 \end{aligned}
\end{equation}

Every connected induced subgraph with at least two vertices admits
such a cut into two connected induced subgraphs. A bridge suffices.
Alternatively, choose a cycle. Upon deleting its edges, each component
contains just one cycle vertex: an outside path joining two cycle
vertices would give a second cycle using an edge of the first.
Put two consecutive cycle vertices, together with their components,
in $Q$, and the rest in $P$. The two crossing edges form a matching.
Their endpoints in $P$ are the ends of a path of length at least two
and are nonadjacent, since the cycle has no chord. Recursing to
singletons counts each edge at the cut separating its endpoints.
Thus $T(C)\ge ed$. Together with~\eqref{eq:density-witness} this
proves~\eqref{eq:density-sum}.

\medskip\noindent\emph{Conditional masses at equality.}
Suppose now that equality holds. Reweight $S$ uniformly on its
support while keeping the conditional laws given $S$ fixed.
Recovery persists and every private tuple keeps its marginal law.
An increase in $d$ would contradict~\eqref{eq:density-sum}, so $S$
was already uniform. Write $p(\cdot)$ for probabilities and $p_v$
for the marginal law of $X_v$. All ensuing mass identities are on
the joint support.

The terms after $nd$ in~\eqref{eq:density-witness} vanish in every
order. For $D\subseteq C$, set $R=C\setminus D$ and put $R$ first.
At each subsequent step $v\in D$,
\[
 \begin{aligned}
 p(y_v\mid s,x_D,y_{F_v})
 &=p(y_v\mid s,x_v,y_{F_v})\\
 &=q\,p(y_v\mid x_v,y_{F_v})
  =q\,p(y_v\mid y_{F_v}).
 \end{aligned}
\]
The first and last equalities use the vanishing mutual informations.
The middle one is Bayes' formula: $s$ is determined after observing
$y_v$ and has probability $1/q$ before it. Multiply over $D$.
Since $Y_C$ is private and $(S,Y_C)$ determines $X_C$, Bayes'
formula again gives
\begin{equation}\label{eq:density-fibers}
 p(x_D\mid s,y_R)
 =\frac{p(x_D\mid s,y_C)\,p(y_D\mid s,y_R)}
        {p(y_D\mid s,x_D,y_R)}
 =q^{-|D|}.
\end{equation}
Every supported $(s,x_D,y_R)$ extends to a joint outcome, proving the
claimed conditional uniformity. For the earlier steps $v\in R$, split
$X_{C-v}$ in the last sum of~\eqref{eq:density-witness} into
$X_{R-v}$ followed by $X_D$. The second term is
$I(Y_v;X_D\mid S,X_R,Y_{F_v})=0$. Summing over $R$ gives
\begin{equation}\label{eq:density-wseparation}
 Y_R\indep X_D\mid S,X_R .
\end{equation}

In every recursive decomposition the terms after $rd$
in~\eqref{eq:density-matching} vanish at every cut, and every
node $A$ satisfies $T(A)=e_G(A)d$. In the notation of that cut,
writing $w_j$ for a value of $W_j$, we have
\[
 \begin{aligned}
 p(x_{a_j}\mid s,w_j,x_Q)
 &=p(x_{a_j}\mid s,w_j,x_{b_j})\\
 &=q\,p(x_{a_j}\mid w_j,x_{b_j})
  =q\,p(x_{a_j}\mid w_j).
 \end{aligned}
\]
Here the middle equality uses recovery on $a_jb_j$ and privacy of
$(W_j,X_{b_j})$. Multiplying and using privacy of $X_U$ gives
$p(x_U\mid s,x_Q)=q^r p(x_U\mid s)$. The last term
in~\eqref{eq:density-matching} shows that the conditional law of
$X_{P\setminus U}$ given $(S,X_U)$ is unchanged on observing $X_Q$.
Thus
\[
 p(x_A\mid s)=q^r p(x_P\mid s)p(x_Q\mid s).
\]
Iterating to singletons and using~\eqref{eq:density-fibers} with
$D=C$ yields
\begin{equation}\label{eq:density-product}
 q^{-n}=p(x_C\mid s)=q^e\prod_{v\in C}p_v(x_v).
\end{equation}
This identity concerns positive atoms only. In particular it gives
no factorization on a Cartesian product of marginal supports.

\medskip\noindent\emph{Retaining a path or a star.}
We can arrange the cuts so that any prescribed shortest path in
$G[C]$, or the closed neighborhood of any vertex in $G[C]$, occurs
as a single node of the recursion. Denote the chosen vertex set by
$J$. It induces a tree. On a cycle of length $\ell$, a shortest path
can meet the cycle only in a consecutive arc: it cannot leave and
return at a different vertex, and an arc longer than $\lfloor\ell/2\rfloor$
edges would admit a shortcut. A closed neighborhood meets the cycle
in at most one vertex unless its center is on the cycle, in which
case it meets three consecutive vertices. Since $\ell\ge5$, in
either case there are two consecutive cycle vertices outside $J$.
If $J$ misses the cycle, avoid also the unique cycle position whose
component contains $J$. Cut off the chosen pair with its branches.
Connectedness of $J$ keeps it entirely in the retained side $P$.
Once that side is a tree, prune outside branches by bridge cuts
until precisely $J$ remains.

For any such tree node, root it at $o$ and take parents before
children. Write $\pi(v)$ for the parent of $v\ne o$ and $B_v$ for
all vertices preceding $v$ in $J$. Then
\[
 T(J)=\sum_{v\ne o} I(X_v;X_{B_v}\mid S)
 \ \ge\ \sum_{v\ne o} I(X_v;X_{\pi(v)}\mid S)
 \ \ge\ (|J|-1)d .
\]
Both inequalities are equalities. By~\eqref{eq:density-shift},
adjacent shares are independent without conditioning. Moreover,
each $X_v$ is independent of all its other predecessors jointly
given $(S,X_{\pi(v)})$. The chain rule therefore factors the
conditional law along this tree:
\begin{equation}\label{eq:density-tree}
 p(x_J\mid s)=p_o(x_o)\prod_{v\ne o}p(x_v\mid s,x_{\pi(v)}).
\end{equation}
In particular the branches at the root are jointly independent
given $(S,X_o)$: the product for each branch is a normalized
conditional law, as one sees by summing from its leaves inward.
No such tree factorization of the full cactus has been assumed.

\medskip\noindent\emph{Uniform core marginals.}
Fix $v\in C$. Let $N$ be its neighbors in $G[C]$, let $J=N\cup\{v\}$,
and set $R=C\setminus J$. In the preceding recursion retaining $J$,
no crossing edge touches $v$ before the node $J$ is reached.
Thus $v\in P\setminus U$ at each such cut. Splitting off
$X_{P\setminus(U\cup\{v\})}$ first in the last term
of~\eqref{eq:density-matching} gives
\[
 p(x_v\mid s,x_{A-v})=p(x_v\mid s,x_{P-v}).
\]
Successively removing the discarded sides gives
$X_v\indep X_R\mid S,X_N$. To add the witnesses, take $D=J$
in~\eqref{eq:density-wseparation} and split off $X_N$ first.
Consequently
\[
 I(X_v;X_R,Y_R\mid S,X_N)
 =I(X_v;X_R\mid S,X_N)+I(X_v;Y_R\mid S,X_N,X_R)=0 .
\]

Let $h(s,x_N)$ be the number of possible $x_v$ given $(s,x_N)$.
The conditional law, including this count, does not change on
observing any compatible $y_R$. By~\eqref{eq:density-fibers} with
$D=J$, each compatible $x_v$ then has mass $1/h(s,x_N)$ and
\[
 p(x_N\mid y_R)=p(x_N\mid s,y_R)=q^{-|J|}h(s,x_N).
\]
The first equality holds because $(X_N,Y_R)$ is private: $N$ is
independent and no witness in $R$ touches $N$. For fixed supported
$x_N$, choose one compatible $y_R$. Privacy makes that same choice
available for every $s$, so the count depends only on $x_N$.
Write it as $h(x_N)$; the set of possible $x_v$ may still vary
with $s$.

On the star rooted at $v$, each neighbor $u$ has conditional mass
$p(x_u\mid s,x_v)=q\,p_u(x_u)$ by edge independence and recovery.
Apply~\eqref{eq:density-tree} and use privacy of $X_N$ to obtain
\begin{equation}\label{eq:density-local}
 p_v(x_v)=
 \frac{p(x_N)}{q^{|N|}h(x_N)\prod_{u\in N}p_u(x_u)} .
\end{equation}
In particular $Z_v=\log p_v(X_v)$ is a function both of $X_v$
and of $X_N$. For $w\in N$, the former description gives
$Z_v\indep X_w$, while the latter shows that $(Z_v,X_w)$ is
private. Together these say $Z_v\indep(S,X_w)$.

For any $u\ne v$, take a shortest path from $v$ to $u$, starting
with $vw$. If $u\ne w$, the factorization~\eqref{eq:density-tree}
on this path gives $X_v\indep X_u\mid S,X_w$. Hence $Z_v\indep X_u$
as well, by the chain rule. Thus $Z_v$ is independent of each other
core share separately. Now~\eqref{eq:density-product} makes
$\sum_{u\in C}Z_u$ constant. Conditioning this sum on $X_v$ leaves
$Z_v$ plus the constants $\mathbb E Z_u$ for $u\ne v$. Therefore
$Z_v$ is constant, proving uniformity. The argument includes the
one-vertex case, with empty products equal to one.
\end{proof}

\subsection{The construction and the extremal ratio}

\begin{lemma}[Assignment of edge copies]\label{lem:density-hall}
Let $H$ be any nonempty finite simple graph with
$\lambda(H)=p/b$ as above. For each integer $t\ge2$, there is a
perfect scheme on $H^+$ with a uniform secret on $t^b$ symbols,
each original share supported on at most $t^{b+p}$ symbols, and
each leaf share uniform on $t^b$ symbols. Omitting the leaves gives
the same upper bound on the original shares for $H$ itself.
\end{lemma}

\begin{proof}
Make $b$ copies of every edge of $H$, labeled $1,\ldots,b$ on
each edge, and give each vertex $p$ slots. A copy may use any slot
at either of its endpoints. For any collection of copies, let $U$
be the union of their endpoints. The collection has size at most
$b\,e_H(U)\le p|U|$, the number of available slots. By Hall's
marriage theorem all copies can be assigned to distinct slots.
When $p=0$ there are no copies to assign.

Take $S$ and the masks $(M_v)_{v\in V(H)}$ mutually independent
and uniform in $(\Z/t\Z)^b$. At $v$ store $M_v$ and, for every
copy $j$ of $uv$ assigned to $v$, the coordinate $(S+M_u)_j$.
Every new leaf at $v$ receives $S+M_v$. The two ends of each edge
recover all secret coordinates by subtraction.

For an independent set, group its observations by the mask they
use. The group indexed by $v$ contains either $M_v$ or a tuple of
functions of $S+M_v$, never both: only neighbors of $v$ see the
translate. Given $S=s$, these groups are independent across $v$,
and each group has a law independent of $s$, even with repeated
coordinates or several copies of a leaf. This proves joint privacy.
Each original share uses at most $b+p$ symbols of base $t$.
\end{proof}

The sum bound~\eqref{eq:density-sum} itself is sharp on $H^+$ for
connected $H$ as in Theorem~\ref{thm:density}. Use a single
coordinate and assign each edge to an arbitrary endpoint, without
a slot constraint. At a fixed vertex the entries use distinct masks
and are independent uniform symbols. Summing over the original
vertices counts one symbol per vertex and one per edge.

\begin{proof}[Proof of Theorem~\ref{thm:density}]
The density of an induced subgraph is a weighted average of the
densities of its components, with weights proportional to their
orders. Every component of a maximizing set therefore maximizes
density. Let $C$ be one such component, with $n$ vertices and $e$
edges. Choosing one leaf per vertex supplies the witnesses, and
Theorem~\ref{thm:witnessed-sum} gives
\[
 n\max_v H(X_v)\ \ge\ \sum_{v\in C}H(X_v)
 \ \ge\ (n+e)d=n(1+p/b)d.
\]
Lemma~\ref{lem:density-hall} attains the bound for every $t^b$.

In any attaining scheme both inequalities are equalities for
every such $C$. The secret and all shares on $C$ are uniform.
For $v\in C$, writing $m_v=|\supp X_v|$, we obtain
$m_v^b=q^{b+p}$. Since $\gcd(b,b+p)=1$, comparison of prime
exponents yields $q=t^b$ and $m_v=t^{b+p}$ for an integer $t\ge2$.
This also gives the necessary common support ceiling, attained
by the construction.
\end{proof}

For example, take two cycles of lengths $r,s\ge5$ meeting at one
vertex and otherwise disjoint. Their union $H$ has $n=r+s-1$
vertices and $n+1$ edges. Every proper induced subgraph has at most
one cycle and thus density at most one. Consequently
\[
 \sigma(H^+)=2+\frac1n,\qquad
 \spec(H^+)=\{t^n:t\in\Z,\ t\ge2\}.
\]
All $n\ge9$ occur. For two pentagons the ratio is $7/4$ without
leaves and $9/5$ with a single leaf at the common vertex
\cite[Theorem~3.1]{BJZ19}. With a leaf at every vertex it is $19/9$,
and the minimum secret support size is $2^9=512$.

\begin{corollary}\label{cor:cactus-sup}
For each integer $g\ge5$, the supremum of $\sigma(G)$ over finite
cacti with an edge and girth at least $g$ is $1+g/(g-1)$. It is not
attained. In particular the supremum for $g=5$ is $9/4$.
\end{corollary}

\begin{proof}
A connected induced subgraph on $m$ vertices with $a$ bridges and
cycle lengths $\ell_1,\ldots,\ell_j$ has
\[
 m-1=a+\sum_i(\ell_i-1),\qquad
 |E|=a+\sum_i\ell_i\le\frac{g}{g-1}(m-1).
\]
Indeed removing one edge of each cycle leaves a tree.
Thus $\lambda(G)<g/(g-1)$, and Lemma~\ref{lem:density-hall}
applied without leaves gives the strict upper bound for every $G$.

For the reverse bound, take $k$ cycles of length $g$ meeting only
at one common vertex. The resulting $H_k$ has $1+k(g-1)$ vertices
and $kg$ edges. It realizes equality in the edge count above and
maximizes its induced density, since $(m-1)/m$ increases with $m$.
By Theorem~\ref{thm:density},
\[
 \sigma(H_k^+)=1+\frac{kg}{1+k(g-1)}
 \longrightarrow 1+\frac{g}{g-1}.\qedhere
\]
\end{proof}

\section{Splitting the vertices of degree two}\label{sec:split}

Let $J=\{v:\deg_G(v)\ge3\}$ and $H=G[J]$. If $H$ is a forest,
every cycle of $G$ contains a vertex of degree two. Split \emph{every}
vertex $v$ of degree two into two copies, one for each incident edge,
and attach a new leaf to each copy. Keep each original edge, using
the designated copy at each end that was split. The resulting graph
$F$ is a forest: neither a new leaf nor its neighbor can lie on a cycle,
and a cycle avoiding these vertices would lie in $H$.

Put $k=c(F)$, the largest order of a nonempty connected set in $F$
such that each of its members has a neighbor outside the set in $F$.
We call such a set a \emph{split core} and identify it with its induced
tree. Let $\pi:F\to G$ send each original vertex or copy to its
original label. Send the new leaf at the copy of $v$ on $uv$ to the
\emph{other} neighbor of $v$ in $G$. The order of a split core counts
both copies if both occur.

\begin{theorem}[Splitting]\label{thm:split}
For a triangle-free cactus $G$ with an edge,
\[
 \sigma(G)<2 \quad\Longleftrightarrow\quad H\text{ is a forest}.
\]
If in addition the girth is at least six and $H$ is a forest, then
\[
 \sigma(G)=2-\frac1k,\qquad
 \spec(G)=\{t^k:t\in\Z,\ t\ge2\}.
\]
At the optimum the secret is uniform. For $k\ge2$ and $q=t^k$,
the share at the image of each leaf of every maximum split core
is uniform on $t^{2k-1}$ symbols. For every listed $q$, the smallest
possible common upper bound on the share support sizes at the optimum
is $t^{2k-1}$.
\end{theorem}

For a unicyclic graph of girth at least five with a degree-two vertex
on the cycle, Gyarmati~\cite[Chapter~5, Theorem~5.7.2]{Gy} proved the
ratio formula by splitting one such vertex. Further splits in a forest
preserve the maximum core order: a degree-two member of a nonsingleton
core is a leaf of that core and can be replaced by the copy on its
internal edge. Conversely the two copies lie in different components,
so a nonsingleton core projects back with an outside neighbor at each
vertex. With several cycles the projection can identify vertices or
create edges between witnesses. We will cut the tree one arc at a time,
keeping track of equality under conditioning.

\subsection{An upper bound over every integer base}

\begin{lemma}[Three ordered lists of forms]\label{lem:forms}
Let $G$ be a properly three-colored graph. For each edge $vu$ prescribe
nonnegative integers $b_{v,u},b_{u,v}$ with $b_{v,u}+b_{u,v}=k$,
where $k\ge1$ is fixed and $b_{v,u}$ counts symbols received at $v$.
For every integer $t\ge2$ there is a perfect scheme with secret uniform
on $(\Z/t\Z)^k$ in which each nonisolated vertex $v$ holds at most
\[
 k-\min_{u\sim v} b_{v,u}+\sum_{u\sim v} b_{v,u}
\]
symbols from $\Z/t\Z$. Isolated vertices have constant shares.
\end{lemma}

\begin{proof}
Assign the three colors, respectively, the coordinate rows in their
usual order, the coordinate rows in reverse order, and the Pascal rows
\[
 \left(\binom{j}{i}\right)_{0\le j<k},
 \qquad i=0,\ldots,k-1 .
\]
The first $h$ rows of one list and the first $k-h$ rows of a different
list form an integer matrix of determinant $\pm1$. For the two
coordinate lists this is immediate. Otherwise expansion along the
coordinate rows leaves the first $a$ Pascal rows on $a$ consecutive
columns. This minor has determinant one: subtract each preceding column
from its successor, working from right to left. Expansion along the top
row and Pascal's identity reduce the assertion to $a-1$, with the
empty minor equal to one. Thus the rows recover the secret even over
a ring of composite order.

For each neighbor $u$, vertex $v$ sends the first $b_{u,v}$ forms
in its list, evaluated on $S$. More precisely, for every used row $i$
of $v$ choose an independent uniform mask $R_{v,i}$, all masks
independent of $S$. Store the mask at $v$ and the same difference
between the form and the mask at every recipient of this row.
Each edge recovers its complementary lists of forms by addition.
An independent set can see, for each mask, either the mask itself or
copies of the difference, never both. Given $S=s$, the observations
grouped by mask are independent, and each group has a law independent
of $s$. This proves privacy for the whole tuple. The prefixes at $v$
are nested, so it stores $\max_{u\sim v}b_{u,v}$ masks in addition
to the prescribed incoming symbols.
\end{proof}

For the upper bound let $G$ be any finite simple graph with an edge
and $H$ a forest. Every nonempty subgraph has a vertex of degree at
most two: a subgraph of minimum degree three would be contained in
$H$. Deleting such vertices successively and coloring in reverse order
gives a proper three-coloring.

We construct counts satisfying
\begin{equation}\label{eq:split-counts}
 \sum_{u\sim v}b_{v,u}-\min_{u\sim v}b_{v,u}\le k-1
 \qquad(\deg v>0).
\end{equation}
First work on $F$, using the tree packing of
Csirmaz and Tardos~\cite[Lemma~3.1 and Section~IV]{CT}.
Root each nontrivial component. Let $s_v$ be the maximum order of
a core containing $v$ in the subtree of $v$ and its descendants,
with each member having an outside neighbor in that subtree.
Take $s_v=0$ if there is no such core. This gives zero at a leaf;
at any other vertex, with child set $B_v$, it gives
\[
 s_v=1+\sum_{u\in B_v}s_u-\min_{u\in B_v}s_u .
\]
Indeed at least one child must be omitted to witness $v$. In every
included branch the parent of the child is already in the core, so the
branch needs its own witnesses. Omit a child of least value and use all
remaining positive branches. At a nonroot, using the parent instead
as witness gives $1+\sum_{u\in B_v}s_u\le k$.

On each edge from parent $p$ to child $v$ take
$b_{p,v}=s_v$ and $b_{v,p}=k-s_v$. To check~\eqref{eq:split-counts},
omit any one summand. Omitting the parent uses the last bound.
Omitting a child leaves at most $s_v-1$ from the remaining children;
add $k-s_v$ at a nonroot, and use $s_v\le k$ at a root.
Discard the new leaf edges and rejoin the copies. At each copy the
incoming count on the original edge was at most $k-1$, since at degree
two the left side of~\eqref{eq:split-counts} is the larger count.
The same inequality therefore holds after rejoining. At all unsplit
vertices the counts are unchanged. Lemma~\ref{lem:forms} gives the
upper bound $2-1/k$ with at most $t^{2k-1}$ possible values per share.

Conversely, if $G$ is a triangle-free cactus and $H$ contains a cycle,
choose one neighbor off the cycle at each of its vertices. These
neighbors are distinct and pairwise nonadjacent, and each touches
only its own cycle vertex: otherwise a path outside the cycle would
join two of its vertices, contrary to the cactus property. The induced
subgraph is a cycle of length at least four with one leaf at each
vertex. Restriction to this sunlet gives $\sigma(G)\ge2$ by
Gyarmati and Ligeti~\cite[Theorem~2.6]{GL}. This proves the threshold
assertion of Theorem~\ref{thm:split}.

\subsection{The entropy cost of cutting one edge}

We need a form of Gyarmati's two-leaf inequality
\cite[Lemma~5.3.3]{Gy}. The cancellation below is related to
\cite[Theorem~5.7.1]{Gy}. Write $d=H(S)$.

\begin{lemma}\label{lem:split-incoming}
Let $U$ be a nonempty tree rooted at $z$. Suppose the induced graph
on $U$, one witness leaf at each vertex, and one further vertex $p$
consists precisely of the tree, its witness edges and $pz$.
Write $Y_u$ for the witness share at $u$ and $W=Y_z$. Then
\begin{equation}\label{eq:split-incoming}
 \sum_{u\in U}H(X_u)\ \ge\ 2|U|d-I(X_p;W).
\end{equation}
\end{lemma}

\begin{proof}
Given $X_z$, both $X_p$ and $W$ determine $S$, and $X_z$ is private.
Thus $I(X_p;W\mid X_z)\ge d$. The identity
\[
 I(X_z;X_p,W)
 =I(X_z;X_p)+I(X_z;W)+I(X_p;W\mid X_z)-I(X_p;W)
\]
gives $H(X_z)\ge d-I(X_p;W)+H(X_z\mid X_p,W)$.
Order $U$ with parents first. For $u\ne z$ let $a$ be its parent
and $E_u$ its predecessors. Then
\[
 H(X_u)\ge d+H(X_u\mid S,X_a)
          \ge d+H(X_u\mid X_p,W,X_{E_u}).
\]
The first inequality uses privacy of $X_a$ and recovery by $X_a,X_u$;
the second uses recovery by $X_p,X_z$. Summing gives the lower bound
$|U|d-I(X_p;W)+H(X_U\mid X_p,W)$.

Since $(X_p,W)$ is private and $X_p,X_z$ recover,
$H(X_U\mid X_p,W)=d+H(X_U\mid S,X_p,W)$.
Expand $I(X_U;Y_{U\setminus\{z\}}\mid S,X_p,W)$ in any witness order.
In the term for $u$ let $L$ consist of $X_p,W$ and the preceding
witnesses. Both $(L,X_u)$ and $(L,Y_u)$ are private, while $X_u,Y_u$
recover. The term is at least
\[
 I(X_u;Y_u\mid S,L)=d+I(X_u;Y_u\mid L)\ge d,
\]
by expanding $I(X_u;S,Y_u\mid L)$ in two orders. Consequently
$H(X_U\mid S,X_p,W)\ge (|U|-1)d$, as required.
\end{proof}

\subsection{Cutting a deepest arc}

Assume from now on that $G$ is a cactus of girth at least six and
$H$ is a forest. For a split core $T$ with $|T|\ge2$ choose at each
$u\in T$ a witness $y_u$ adjacent to $u$ in $F$ but outside $T$.
Together they form a tree $D$ with the witnesses as new leaves,
since $F$ is a forest. In this subsection $X_u$ denotes the share
at $\pi(u)$, and $Y_u$ the share at $\pi(y_u)$. The symbols index
occurrences: two summands can refer to the same random variable.

\begin{lemma}\label{lem:split-sum}
For any such $T$ and any designated leaf $o$ of $T$,
\begin{equation}\label{eq:split-sum}
 \sum_{u\in T} H(X_u)\ge (2|T|-1)d .
\end{equation}
At equality $S$ and $X_o$ are uniform on their supports. We need the
privacy and recovery conditions only on the subgraph of $G$ induced by
the images of $D$.
\end{lemma}

\begin{proof}
We induct on $|T|$, keeping $G,F$ and the projection fixed.
No leaf of $F$ lies in $T$: it would have no outside neighbor.
Thus the edges of $T$ project to distinct original edges, and each
split copy in $T$ is a leaf of $T$. At every vertex of $D$, distinct
neighbors have distinct images, by the rule for artificial leaves.
In particular every path in $D$ projects to a nonbacktracking walk.

\emph{Cycle arcs.}
Let $Q$ be a cycle of length $g$. Deleting the edges of $Q$ separates
its vertices into distinct components, since an outside path between
two of them would give another cycle sharing an edge with $Q$.
The edges of $T$ projecting onto $Q$, if any, therefore form a single
path $v_0,\ldots,v_\ell$ in $T$, with $\ell\le g$. Indeed a path in $T$
between two such edges cannot leave $Q$ and return to another vertex
of $Q$. Returning to the same vertex would require two copies of that
vertex, but a split vertex of $Q$ has no off-cycle incidence in $G$.
The path can traverse the whole cycle: in that case its endpoints
are the two copies of one vertex. Conversely, if a position on $Q$
has two copies in $T$, both incident cycle edges occur, ending at those
copies, so the path makes this full traversal.

Call an arc \emph{long} if $\ell\ge g-3$. If $D$ has a repeated
image, a shortest path between equal images projects to a simple
cycle: the walk cannot immediately reverse and has no internal
repetition. If the projection is injective but has an extra adjacency,
the path between the corresponding vertices closes to a simple cycle
with that extra edge. In either case a path of $D$ runs along at least
$g-1$ edges of a cycle of length $g$, at most two of them witness
edges. This requires a long arc in $T$. Thus if there is no long arc,
$D$ projects to an induced tree; the ordinary core bound and its equality
case in Theorem~\ref{thm:witnessed-sum} give the assertion.

\emph{Choice of cut.}
Root $T$ at $o$. The entrance of an arc is its vertex nearest the root.
Among the long arcs choose one with deepest entrance, say $v_j$.
Reverse its indexing if necessary to have $j\le\lfloor\ell/2\rfloor$.
Put
\[
 r=\max\{1,j,\ell-g+3\},\qquad p=v_r,\qquad z=v_{r+1}.
\]
Since $g\ge6$ and $g-3\le\ell\le g$, we have
$r\le\min\{\ell-2,g-3\}$. Both $p$ and $z$ are interior vertices
of the arc and hence unsplit. In particular $p\ne o$, and $z$ is a
child of $p$. Delete $pz$, writing $U$ for the component at $z$ and
$T'$ for the one at $p$. The witness $y_z$ projects off $Q$: both
cycle neighbors are already used at $z$, and $Q$ has no chord.
Write $W=Y_z$. We check separately the two properties of this cut.

\emph{The part below the cut.}
The tree on $p,U$ and the witnesses of $U$ projects to an induced
tree. Indeed, a path in it running along $Q$ can use at most
$\ell-r+1\le g-2$ edges: the arc from $p$ to $v_\ell$ and possibly a
witness edge at the latter end. There is no witness at $p$ in this
part, and the internal positions already use both cycle incidences.
A collision or extra adjacency would therefore give, by the preceding
path argument, a long arc of some other cycle with an edge in $U$.
Its entire arc lies in $U$, since it is connected in $T$ and cannot
use $pz$, which belongs to $Q$. Its entrance is deeper than $v_j$,
a contradiction.

\emph{The part retained.}
The image of $y_z$ is distinct from and nonadjacent to every image
of $T'$ and its witnesses. To see this, delete the edges of $Q$ and
let $K_z$ be the component at $\pi(z)$. No vertex of $T'$ projects
into $K_z$: a path from $p$ into it must visit $\pi(z)$, whose only
preimage in $T$ is $z$. A witness of $T'$ could enter $K_z$ only at
$\pi(z)$, via $\pi(p)$ or $\pi(v_{r+2})$. The first vertex is unsplit
and $p$ did not choose its tree neighbor $z$ as witness. The second
has no preimage in $T'$: $v_{r+2}$ lies in $U$, and $r+2\le g-1$
excludes a second copy by the full-traversal observation above.
This proves the claim, since $\pi(y_z)$ lies in $K_z$ off the cycle
and all its neighbors stay in $K_z$.

\emph{Conditioning.}
Lemma~\ref{lem:split-incoming} gives
$\sum_{u\in U} H(X_u)\ge 2|U|d-I(X_p;W)$.
For each supported $W=w$ the law on the images of $T'$ and their
witnesses satisfies the same hypotheses: any independent set there
remains independent upon adjoining $\pi(y_z)$, so its tuple is still
private after conditioning, with unchanged secret law. Recovery also
persists. The old witnesses remain outside $T'$, and $o$ is still
a leaf of $T'$ since $p\ne o$. In particular $|T'|\ge2$.
Induction followed by averaging gives
\[
 \sum_{u\in T'} H(X_u)
 \ge (2|T'|-1)d+\sum_{u\in T'}I(X_u;W).
\]
The term at $p$ cancels the cost of the cut. This proves
\eqref{eq:split-sum}. At equality, $I(X_o;W)=0$ since $o\ne p$,
and equality holds on $T'$ for every supported $w$. By induction
$S$ and $X_o$ are uniform under each such conditioning. Their laws
are unchanged by the conditioning, so they are uniform unconditionally.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:split}]
For $k\ge2$, apply Lemma~\ref{lem:split-sum} to any maximum split core.
Even with repeated images its sum is at most $k\max_v H(X_v)$,
giving the matching lower bound. At the optimum all $k$ summands
equal $(2-1/k)d$. Designating any leaf $o$ gives uniformity of $S$
and of the share at $\pi(o)$. If that share has $m$ possible values,
then $m^k=q^{2k-1}$. Coprimality of $k$ and $2k-1$ gives $q=t^k$
and $m=t^{2k-1}$. For $k=1$ either endpoint of an edge, with the
other as its witness, gives the same conclusion by the singleton
case of Theorem~\ref{thm:witnessed-sum}. The construction above attains
every listed size with the stated common support bound.
\end{proof}

\subsection{Why the ordinary core size can be too small}

Consider the hexagon $A,B,C,D,Q,P$ in cyclic order with a leaf at
each of $B,C$ and no others. An ordinary graph core requires distinct,
pairwise nonadjacent outside witnesses, each adjacent to just its
assigned core vertex. The path $A,B,C$ has such witnesses: $P$ and
the two leaves. A larger core cannot contain a leaf of $G$, and each
internal vertex of its path on the hexagon must have degree at least
three in $G$. Thus the only candidate of size at least four is
$A,B,C,D$. Its endpoint witnesses $P,Q$ are adjacent. The ordinary
maximum is three, whereas in $F$ the path on the corresponding copies
of $A,B,C,D$ has a witness at each vertex. No longer core is possible,
since only $B,C$ can be internal vertices. The ratio is therefore
$7/4$ and the spectrum consists of fourth powers.

More generally, attach any number of leaves at each vertex of an
$n$-cycle, $n\ge6$, leaving at least one position bare.
If $m$ is the longest cyclic run of positions bearing leaves, with
$m=0$ for a bare cycle, then $k=m+2$. Each run in the split forest
can be extended by its two boundary copies, and internal vertices
of a nonsingleton core must be consecutive leaf-bearing positions.
For a bare cycle each original edge gives a two-vertex core.
With just one bare position the two boundary copies have the same
image and the exponent is $n+1$.

\section{Branching at ratio two}\label{sec:branch}

Let $G$ be a cactus of girth at least six. Put
$J=\{v:\deg_G(v)\ge3\}$ and $H=G[J]$. In this section $H$ contains
a cycle. Starting with $H$, repeatedly delete vertices of current
degree less than two, and call the remaining graph $K$. A \emph{branch}
is a vertex $v$ with $\deg_K(v)\ge3$. We distinguish its degree in $K$
from its degree in $G$.

\begin{theorem}\label{thm:branch}
Let $G$ be a cactus of girth at least six, and suppose the subgraph $H$
induced by its vertices of degree at least three contains a cycle.
Then $\sigma(G)\ge2$, and the following alternatives hold.
\begin{enumerate}
\item[\textup{(i)}] If every component of $H$ has at most one cycle, then
$\sigma(G)=2$ and $\spec(G)=\{q\in\Z:q\ge2\}$.
\item[\textup{(ii)}] If a component of $H$ has at least two cycles and
every branch has degree three in $G$, then
$\sigma(G)=2$ and $\spec(G)=\{t^2:t\in\Z,\ t\ge2\}$.
\item[\textup{(iii)}] If some branch has degree at least four in $G$,
no finite perfect scheme on $G$ has ratio two.
\end{enumerate}
In \textup{(i)} and \textup{(ii)}, for every listed $q$ the smallest
possible common upper bound on the share support sizes at ratio two
is $q^2$.
\end{theorem}

Deleting leaves and isolated vertices preserves the cycles. In a
component containing a cycle the surviving part is connected and has
minimum degree two. It is a cycle precisely when the component had just
one cycle: removing a leaf preserves the difference between its numbers
of edges and vertices. Thus \textup{(i)} is exactly the case of no
branches. For a subcubic cactus, \textup{(i)} and \textup{(ii)} exhaust
the possibilities when $H$ contains a cycle. Part~\textup{(iii)} alone
does not assert a strict inequality for the infimum.

\subsection{A local inequality}

Write $d=H(S)>0$ and $q=|\supp S|$. We use the following form of the
two-step estimate of Gyarmati and Ligeti~\cite[Lemma~2.7]{GL}, allowing
a tuple in the last position. Juxtaposition of variables denotes their
joint observation.

\begin{lemma}\label{lem:branch-local}
Suppose $AB,CB,BD,DE$ recover $S$ and $ACDT,ACET,BT$ are private.
Then
\begin{equation}\label{eq:branch-local}
 H(B)+H(D)+I(A;C)-I(D;T)\ \ge\ 4d .
\end{equation}
At equality $B\indep A$, $B\indep C$, $A\indep C\mid B,S$, and
$H(B\mid A,C)=H(B)+I(A;C)-d$.
\end{lemma}

\begin{proof}
Privacy of $ACET$ and recovery by $DE$ give
$H(D\mid A,C,T)\ge H(D\mid A,C,E,T)\ge d$.
Similarly $H(B\mid A,C,D,T)\ge d$. Hence
\[
 2d\le H(B,D\mid A,C,T)
 \le H(B\mid A,C)+H(D\mid S,B,T),
\]
where $AB$ recovers $S$ in the last step. Since $BT$ is private
and $BD$ recovers,
\[
 H(D\mid S,B,T)=H(D)-I(D;T)-I(D;B\mid T)-d.
\]
Both $AB$ and $CB$ recover, so $I(A;C\mid B)=d+I(A;C\mid B,S)$.
The chain rule gives
\begin{equation}\label{eq:branch-star}
\begin{aligned}
 H(B\mid A,C)
 &= H(B)+I(A;C)-d\\
 &\quad-I(B;A)-I(B;C)-I(A;C\mid B,S).
\end{aligned}
\end{equation}
Substitution proves the inequality and the equality conditions.
\end{proof}

For a nonbacktracking walk $b,u,f$ in $K$, use $B=X_b$ and $D=X_u$.
Take $A,C$ at any two distinct neighbors of $b$ other than $u$,
and $E$ at any neighbor of $u$ other than $b,f$, all in $G$.
For $T$ take the shares of any subset of $N_G(f)\setminus\{u\}$.
These choices satisfy Lemma~\ref{lem:branch-local}. Indeed, in the
tree of the indicated positions each pair required to be nonadjacent
is joined by a path of length two to four. Its image is nonbacktracking,
so a repeated vertex or an extra adjacency would give a cycle of
length at most five. This argument concerns only the indicated positions
and does not require a global choice of independent witnesses.

Let $v_0,\ldots,v_{\ell-1}$ be a cycle in $H$, with indices read modulo
$\ell$. Write $V_i=X_{v_i}$ and choose $Y_i$ at a neighbor of $v_i$
other than its two cycle neighbors. Apply~\eqref{eq:branch-local} with
$(A,B,C,D,E,T)=(V_{i-1},V_i,Y_i,V_{i+1},Y_{i+1},Y_{i+2})$.
The mutual informations cancel on summing over $i$, giving
\begin{equation}\label{eq:branch-cycle}
 \sum_i H(V_i)\ge 2\ell d .
\end{equation}
This proves the lower bound. For a cactus one can also restrict to the
induced cycle with one leaf at each vertex and use the sunlet theorem
of Gyarmati and Ligeti~\cite[Theorem~2.6]{GL}.

Suppose from now until the constructions that every share entropy is
at most $2d$. Then all cycle vertices in~\eqref{eq:branch-cycle}
attain the cap. Moreover $S$ is uniform: making it uniform on its support
while keeping the conditional share laws fixed preserves all private
marginals and recovery, so an increase of $d$ would contradict
\eqref{eq:branch-cycle}. In particular $d=\log q$.

\subsection{Propagation through a branching component}

Fix a component $K'$ of $K$ containing a branch. For a directed edge
$b\to u$ of $K'$, attach a pair of distinct neighbors $a,c$ of $b$ in
$G$, both different from $u$ and at least one in $K'$. Call this a
state, of value $I(X_a;X_c)$. States exist because
$\deg_{K'}(b)\ge2$ and $\deg_G(b)\ge3$.

Along a nonbacktracking walk $b,u,f,g$ of $K'$, the value of any state
at $b\to u$ is at least that of any state at $f\to g$ whose pair
contains $u$. Indeed, use the other member of the latter pair for
the singleton $T$ in~\eqref{eq:branch-local} and apply the cap.
We show that every such comparison is an equality.

Consider the directed graph on directed edges of $K'$ in which a
transition appends one edge without immediate reversal. This graph
is strongly connected. To reverse $b\to u$, first delete $bu$ in
$K'$. The component at $u$ still contains a cycle: for a nonbridge
this follows since $K'$ has at least two independent cycles, and for
a bridge only $u$ in its component could have dropped below degree
two. From $u$ follow a shortest path to a cycle, traverse the cycle
and return along the path. One can now take $u\to b$. Such detours
remove immediate reversals from any walk between directed edges.

If $K'$ is bipartite, take any two states whose tails lie in the same
part; otherwise take any two states. Denote the target edge by $f\to g$
and select a member $u$ of its pair in $K'$. We can reach $u\to f$
from the initial edge in an odd number of transitions. In the bipartite
case this parity is forced. Otherwise route through a directed odd cycle
in the transition graph, making an extra circuit if necessary. Append
$f\to g$. Along this even route apply the comparison two transitions
at a time, choosing each intermediate pair to contain the preceding
vertex. The prescribed final pair is admissible by construction.
Interchanging the states proves equality.

Write $z_v$ for the common value at tail $v$. Thus $z_b=z_f$ along
$b,u,f$ as above. Every initial state admits a continuation by two
transitions and an admissible final pair containing $u$. Equality of
the two values forces $H(X_b)=H(X_u)=2d$ and equality
in~\eqref{eq:branch-local}. In particular all the conclusions of
Lemma~\ref{lem:branch-local} hold for the center and pair of every state.
We also have the tuple bound
\begin{equation}\label{eq:branch-tuple}
 I\bigl(X_a;X_{N_G(v)\setminus\{a\}}\bigr)\le z_v
 \qquad (av\in E(K')) .
\end{equation}
Indeed, enter $v$ along a walk $p,a,v$ of $K'$ and use the full
remaining neighborhood of $v$ for $T$. The initial value is $z_p=z_v$.

\subsection{A common variable at a branch}

Choose a branch $v$ of $K'$, three of its neighbors $a,b,c$ in $K'$,
and put
\[
 D=X_v,\qquad A=X_a,\quad B=X_b,\quad C=X_c,\qquad z=z_v .
\]
Each pair among $A,B,C$ has mutual information $z$, by taking the
state pointing toward the third neighbor. By~\eqref{eq:branch-tuple},
$I(A;B,C)=z$, and likewise after cyclic permutation. Thus each pair
is conditionally independent given the third.

Let $R$ be the connected component of the realized edge in the bipartite
graph on $\supp A$ and $\supp B$ whose edges are the supported pairs.
It is a function of $A$ and also of $B$. On an edge the conditional
law of $C$ given the pair is both its law given the first endpoint and
its law given the second. Hence the law is constant on each component,
so $C\indep (A,B)\mid R$. Since $A\indep B\mid C$, their common
function $R$ is determined by $C$: at each supported conditioning value
the two independent copies of the function agree almost surely and
therefore are constant. It follows that $A\indep B\mid R$ as well,
since the law of the pair given $C$ equals its law given the corresponding
$R$. Consequently
\[
 H(R)=I(A;B)=z .
\]
Equality in Lemma~\ref{lem:branch-local} at the three states starting
at $v$ makes $D$ independent of each of $A,B,C$ separately and gives
$A\indep B\mid D,S$. Applying the same common-function argument shows
that $R$ is a function of $(D,S)$, and $R\indep D$.

By~\eqref{eq:branch-star} at $v$, $H(D\mid A,B)=d+z$.
Given $D$, both $(A,B)$ and $C$ recover $S$, so
$I(A,B;C\mid D)\ge H(S\mid D)=d$. The neighbors of $v$ form an
independent set. Using privacy of $ABC$ and recovery by $AD$, we get
\begin{equation}\label{eq:branch-half}
\begin{aligned}
 d\le H(D\mid A,B,C)
 &=H(D\mid A,B)+I(A,B;C)\\
 &\quad-I(A,B;C\mid D)-I(D;C)\le 2z .
\end{aligned}
\end{equation}

To obtain a bound in the opposite direction, choose a neighbor $f$
of $a$ in $K'$ different from $v$, and a neighbor $e$ of $a$ in $G$
different from $v,f$. Put $E=X_e$, $F=X_f$. The states at $a\to v$
and $a\to f$, with pairs $\{e,f\}$ and $\{v,e\}$ respectively, give
\begin{equation}\label{eq:branch-arm}
 I(E;F)=I(D;E)=z_a,\qquad
 H(A\mid E,F)=d+z_a,\qquad D\indep E\mid A,S .
\end{equation}
The tuple $DEF$ is private. Hence, given $D$, the function $R=R(D,S)$
is independent of $(E,F)$. Since $R\indep D$, we have
$R\indep(D,E,F)$. Also $(R,E,F)$ is private: $R$ is a function of $B$
and the vertices $b,e,f$ are pairwise nonadjacent by the girth hypothesis.
Now $R$ is a function of $A$ and $AE$ recovers, whence
\[
 d+z_a=H(A\mid E,F)
 =H(R\mid E,F)+H(A\mid R,E,F)\ge z+d .
\]

The next bound is needed separately on each fiber of $R$.
Fix $r\in\supp R$, write $p_r=\Pr(R=r)$, and use $H_r,I_r$ for entropy
and mutual information under the conditional law given $R=r$. We claim
\begin{equation}\label{eq:branch-pointwise}
 z_a=I_r(D;E\mid S)\le I_r(D;A\mid S)
     =H_r(S\mid D)=\log(qp_r).
\end{equation}
Indeed, $I_r(D;E)=I(D;E)=z_a$ since $R\indep(D,E)$. In the conditional
law $S$ is independent of $E$ by privacy of $(R,E)$, and independent
of $E$ given $D$ as well: given $D$, the variable $E$ is independent
of $(S,R)$ by privacy of $DE$ and $R=R(D,S)$. The chain rule therefore
gives $I_r(D;E\mid S)=I_r(D;E)$. The inequality is data processing:
$D\indep E\mid A,S$ in~\eqref{eq:branch-arm} persists on this fiber
because $R$ is a function of $A$. For the next equality, $D\indep A$
and $S\indep A$ also persist separately on this fiber. Expanding
$I_r(D,S;A)$ in two orders and using recovery by $AD$ gives the claim.

Finally, for each fixed $x\in\supp D$ the secret given $D=x$ is uniform
on $q$ values. Exactly $qp_r$ of these values satisfy $R(x,S)=r$,
since $R\indep D$. This proves the last equality
in~\eqref{eq:branch-pointwise} and shows that $qp_r$ is an integer.
Averaging the bound gives
\[
 z\le z_a\le \sum_r p_r\log(qp_r)=d-H(R)=d-z.
\]
Together with~\eqref{eq:branch-half} this forces $z=z_a=d/2$.
Every summand $\log(qp_r)$ is at least $z_a$, so equality holds for
each supported $r$. Thus
\[
                    qp_r=\sqrt q\in\N .
\]
In particular $R$ is uniform on $\sqrt q$ values. Its entropy alone
would not imply the divisibility assertion.

\subsection{A fourth neighbor}

If $v$ has a fourth neighbor in $G$, let $P$ be its share and write
$U=(U_1,U_2,U_3,U_4)=(A,B,C,P)$. Applying~\eqref{eq:branch-tuple} to the three neighbors
$a,b,c$ and discarding entries where necessary gives
\[
 \sum_{i=1}^4 H(U_i)-H(U)
 =I(A;B,C,P)+I(B;C,P)+I(C;P)\le3z.
\]
The tuple $U$ is private, and each entry $U_i$ recovers $S$ together
with $D$. Thus $H(U_i\mid D,S)=H(U_i\mid D)-d\le H(U_i)-d$, and
\[
\begin{aligned}
 0\le H(D\mid S,U)
 &= H(D\mid S)+H(U\mid D,S)-H(U\mid S)\\
 &\le 2d+\sum_{i=1}^4\bigl(H(U_i)-d\bigr)-H(U)\\
 &\le -2d+3z=-d/2 .
\end{aligned}
\]
This contradiction proves part~\textup{(iii)}.

\subsection{Realizations and support ceilings}

We use Lemma~\ref{lem:forms} with $m$ secret coordinates over
$\Z/t\Z$. A cactus can be properly colored with three colors by
extending a coloring over successive edge and cycle blocks, each with
at most one previously colored vertex. Recall that nonnegative integral
incoming counts $d_{v,u}+d_{u,v}=m$ on each edge $vu$ give a share
at every nonisolated vertex $v$ of at most
\begin{equation}\label{eq:branch-load}
 m+\sum_{u\sim v}d_{v,u}-\min_{u\sim v}d_{v,u}
\end{equation}
base-$t$ symbols. The secret is uniform on $t^m$ values. Indeed, $v$
uses the first $m-d_{v,u}$ forms of its color on the edge to $u$.
It stores an independent uniform mask for each form it uses anywhere;
all recipients of that form store the same difference of its value on
$S$ and the mask. Complementary prefixes recover the secret on each
edge. An independent set sees from each mask at most the mask itself
or copies of one difference, never both. These observations are jointly
private by independence of the masks given the secret and uniformity
of their translates. We give isolated vertices constant shares. On an
oriented edge we assign all $m$ incoming symbols to its head.

In case~\textup{(i)}, take $m=1$ and $t=q$. Orient each tree component
of $H$ away from a root. In a unicyclic component orient its cycle
consistently and its attached trees away from the cycle. Direct edges
between $J$ and its complement toward the complement and all remaining
edges arbitrarily. Each vertex of $J$ has at most one incoming edge,
and at a vertex of degree at most two the sum minus the minimum in
\eqref{eq:branch-load} is at most one. Thus every share uses at most
two symbols.

In case~\textup{(ii)}, take $m=2$ and assign one incoming symbol to
each end of every edge of $K$. Orient the edges pruned from $H$ away
from $K$, rooting the detached tree components arbitrarily. This is
possible since the removed vertices form a forest, each tree of which
has at most one edge to $K$: a cycle or a path joining two retained
positions could not have been pruned. Direct the other edges as before.
At a branch the three counts are $1,1,1$. At a vertex of $K$ of degree
two in $K$, two counts are one and all others zero. At vertices of
$J$ outside $K$ at most one count is nonzero, and it is at most two.
At vertices outside $J$ there are at most two counts. In all cases
the sum minus the minimum is at most two, giving at most four symbols.
This realizes every $q=t^2$.

In both constructions the support of every share has size at most
$q^2$. Conversely, at ratio two each vertex of a cycle of $H$ has
entropy $2\log q$ by~\eqref{eq:branch-cycle} and uniformity of the
secret. Its support has at least $q^2$ elements. This proves the
remaining assertions of Theorem~\ref{thm:branch}.

\subsection{A smallest pair with the same degree sequence}

\begin{corollary}\label{cor:matched}
Fix an integer $g\ge6$. Among connected subcubic cacti of girth at least $g$,
the smallest order of two graphs with the same degree sequence,
optimal ratio two and different support spectra is $4g-1$.
The two graphs can have the same cycle lengths as well.
\end{corollary}

\begin{proof}
Take two disjoint $g$-cycles joined by an edge. Add a leaf at each
cycle vertex other than the two endpoints of the joining edge.
Subdivide either the joining edge or one leaf edge once. Both graphs
have $2g$ vertices of degree three, one of degree two and $2g-2$
leaves. In the first graph $H$ consists of two disjoint cycles.
In the second they are still joined in $H$. Theorem~\ref{thm:branch}
gives $\mathcal P_1$ and $\mathcal P_2$, respectively.

Conversely, the common degree sequence fixes the number $r$ of
cycles, since a connected cactus has $|V|-1+r$ edges. By
Theorems~\ref{thm:split} and~\ref{thm:branch}, one graph has a
component of $H$ containing two cycles, so $r\ge2$ and there are at
least $2g$ vertices of degree three: distinct cycles in a subcubic
cactus are vertex-disjoint. If there were no degree-two vertices,
deleting the leaves in either graph would leave a connected $H$
containing all $r$ cycles, contradicting the difference of spectra.
Write $n_i$ for the number of degree-$i$ vertices. The degree sum gives
$n_1=n_3+2-2r$. Thus for $r=2$ we have
$|V|=2n_3+n_2-2\ge4g-1$. For $r\ge3$, at least $rg$ vertices lie
on cycles, so $n_2+n_3\ge rg$. Consequently
$|V|\ge rg+2g+2-2r>4g-1$.
\end{proof}

\section{Scope and checks}\label{sec:verification}

The threshold $\sigma(G)<2$ is characterized for triangle-free cacti.
The exact spectrum below two proved here assumes girth at least six.
For a general cactus, short cycles can change the witness conditions.
Even at girth six the obstruction in Theorem~\ref{thm:branch}(iii)
by itself does not decide whether ratios can tend to two while
the number of possible secrets grows. The density theorem applies
when suitable private leaves are present. Determining the optimal
ratios and spectra for all other branching components remains open.

The Python checks cover complementary prefixes through dimension 16,
split cores, the two-pentagon allocation and the pairs in
Corollary~\ref{cor:matched} for $6\le g\le40$.

Lean verifies selected steps. Given a recursive matching partition and
witnesses, it derives the sum inequality from graph access and
submodularity. It verifies the density construction and, given an
incidence lift to an acyclic split graph, constructs a three-coloring
and compatible counts for the masking scheme. For girth at least six
the cycle bound follows directly from graph access. Lean also checks
the square conclusion from the common-variable bounds and the degree
arithmetic of Corollary~\ref{cor:matched}. The existence of the
decompositions, distributional rigidity and construction of the common
variable remain paper proofs.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex assisted with literature searches, proof search, mathematical derivations, implementation, formalization and drafting. The author directed the work and is responsible for the mathematical claims.

\section*{Data availability}
The supplement contains the finite checks, Lean sources, dependency manifest, audit transcript and reproduction instructions. The finite checks generate their examples without external data.

\def\bibliofont{\normalfont\normalsize}
\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}